\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Scales of exponential Abel transitions: Uniform recovery of the unit and criteria for multiplication},pdfauthor={Etsuo Kato}}
\definecolor{navy}{HTML}{143452}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newtheorem{fact}[theorem]{Fact}
\newcommand{\shorttitle}{Scales of exponential Abel transitions}
\author{Etsuo Kato}
\date{28 December 2026}

\newcommand{\Z}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\NN}{\mathbb N}
\title{\color{navy}Scales of exponential Abel transitions\\[4pt]\large Uniform recovery of the unit and criteria for multiplication}
\begin{document}
\maketitle
\begin{abstract}
For $C^2$ Abel coordinates with positive derivatives and unequal exponential parameters, we recover the number one by a single parameter-free formula using order, addition and the transition map. The formula compares the drift remainder with its halving width and remains valid when the limiting drift is constant. On a bounded interval each transition defines an ordered field isomorphic to the real field. Using Hieronymi and Walsberg's theorem on Miller's conjecture, we show that the integers and ordinary multiplication are both definable exactly when some definable set is dense and codense in some open interval. For nonconstant drift we also characterize multiplication by normalized time differences. We compute mixed quotient limits for phase windows up to length one, including the contribution of adjacent samples at the endpoint. Whether every unequal analytic transition defines multiplication remains open.
\end{abstract}

\section{What is known and what is asked}
Put $E_a(x)=e^x-a$. Let $A,B$ be real analytic Abel coordinates with positive derivatives on invariant right rays, with
\[
 A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1.
\]
The coordinates are unbounded by iteration. On suitable right rays put
\[
 X=B^{-1},\quad H=A\circ X,\quad \M=(\R;<,+,H).
\]
Here $p,q\in\R$, $p\ne q$. Take open invariant rays and restrict $X,H$ to a common ray $(T,\infty)$ on which both compositions are defined. Only the graph of the partial function $H$ is named. We allow real parameters unless indicated and write $\NN=\{0,1,2,\ldots\}$. A uniform definition uses the same formula for all such data, including all choices of the ray.

\begin{fact}[Analytic input, {\cite[Theorem 6.6]{T}}]\label{inputs}
For analytic coordinates the continuous one-periodic drift $P$ characterized by $H(t)-t=P(t)+o(1)$ as $t\to\infty$ is nowhere real analytic.
\end{fact}

\paragraph{Scope of the proofs.}
Lemma~\ref{sep} constructs the drift directly. The $C^2$ results, including Proposition~\ref{field}, Theorems~\ref{criterion} and~\ref{one}, and Corollary~\ref{disp}, use neither Fact~\ref{inputs} nor the results of \cite{C}. In the analytic case we use only nowhere analyticity from \cite[Theorem 6.6]{T}. It gives nonconstancy and excludes flat intervals of $P'$. The special case of Proposition~\ref{field} for analytic coordinates recovers \cite[Corollary 3.4 and Proposition 3.6]{C}. Compare \cite[Lemma 6.1]{T} on the period group. Section~\ref{noise} uses Hieronymi and Walsberg's open-core theorem \cite[Theorem A]{Miller}.

For background on additive expansions see \cite{HW,FHW,HT}. We do not use the o-minimality of individual Abel functions, known under additional restrictions \cite{CKP}.

For the mixed-base phase law and circle map see Justus \cite{J1,J2} and the discussion in \cite[Section 9]{T}. We claim no priority for circle regularity. Our focus is the comparison of two scales accessible through the transition alone.

\begin{prop}[Field structure and ordinary multiplication]\label{field}
Allow $C^2$ coordinates with positive derivatives in the same setting. Then $\M$ is \emph{field-type}: on some bounded open interval it defines operations making the interval, with its usual order, isomorphic as an ordered field to the real field. Moreover, the following are equivalent, allowing parameters:
\begin{enumerate}
\item $\M$ is not of type~A, i.e., it defines a set dense in a nonempty open interval with a definable ordering of type $\omega$.
\item $\M$ defines both $\Z$ and ordinary real multiplication.
\end{enumerate}
If the limiting drift $P$ of Lemma~\ref{sep} is nonconstant, in particular for analytic coordinates, $\Z$ is automatic. In this case ordinary multiplication is definable exactly when $\M$ is not of type~A.
\end{prop}
\begin{proof}
We use Lemma~\ref{sep}, Proposition~\ref{width} and the period predicate of Theorem~\ref{one}, proved independently below. By Lemma~\ref{sep}, the absolute unit increment of $H-\mathrm{id}$ is positive and tends to zero. Thus $H$ cannot be affine on a tail. On the connected ray $H''$ cannot vanish identically, so by continuity a bounded open subinterval exists on which $H$ is non-affine. Apply \cite[Fact 1.1, arXiv v3 numbering]{HW} to this $C^2$ restriction. Field-type concerns transported operations and by itself does not identify either operation with the ambient one.

If (1) holds, \cite[Fact 1.3, arXiv v3 numbering]{HW} now gives type~C, so every compact set in every finite dimension is definable. To recover $\Z$ and ambient multiplication, we decode compact sets using the defect $d$ of Section~\ref{fixed}. Choose $b$ so late that $f(x)=d(b+x)$ is positive and strictly decreasing for $x\ge0$ by Proposition~\ref{width}, with limit zero by Lemma~\ref{sep}. We may use $1$ as a parameter here. The map $f$ is a homeomorphism onto $(0,f(0)]$. Both
\[
 \{0\}\cup f(\NN),\qquad
 \overline{\{(f(x),f(y),f(xy)):x,y\ge0\}}
\]
are compact, hence definable. Their descriptions are external. Pulling back the first set gives $\NN$. Intersect the second set with $(0,f(0)]^3$ and pull back by $(x,y,z)\mapsto(f(x),f(y),f(z))$. This gives exactly the nonnegative multiplication graph. Indeed that graph is closed in $[0,\infty)^3$, so its image under the coordinatewise homeomorphism is relatively closed in $(0,f(0)]^3$. Signs and additive inverses give (2). Conversely, (2) orders the positive rationals by their first representing pair of positive integers, ordered by sum and then numerator.

If $P$ is nonconstant, the period predicate in Theorem~\ref{one} defines $\operatorname{Per}(P)$ without parameters. This is a proper closed subgroup containing $1$, hence $m^{-1}\Z$ for some positive integer $m$. As in \cite{C}, fixed $m$-fold addition gives $\Z$. To remove parameters from any definition of multiplication, quantify over the parameter tuples for which the formula gives an ordered field operation with the given addition, order and unit $1=\min\Z_{>0}$. Such operations agree on rationals and hence everywhere by continuity in the order topology. This argument is per transition.
\end{proof}
\section{A quotient criterion}
The difference equation below abstracts the halving-time argument of \cite[Section 2.5]{C}, where the errors are asymptotic to a positive multiple of $n^{-3}$. Compare Hieronymi \cite[Theorem 1.8 in the arXiv version]{Hi} on increasing sequences in expansions of the real field. Here the quotients are external numerical comparisons. Curvature converts them into solutions of additive equations.

For two positive sequences $a_i,b_j$ tending to zero, definable or not, put
\[
 L(a,b)=\bigcap_{N\in\NN}\overline{\{b_j/a_i:i,j\ge N\}}\ \cap (0,\infty).
\]
This set is relatively closed in $(0,\infty)$ and unchanged by finite initial modifications. Both indices must escape.
\begin{theorem}\label{criterion}
For $C^2$ transitions with nonconstant limiting drift the following are equivalent.
\begin{enumerate}
\item Ordinary multiplication is definable without parameters in $\M$.
\item There is a definable strictly decreasing positive null sequence $a_i$ with $a_{i+1}/a_i\to1$.
\item There are definable positive null sequences $a,b$ with $L(a,b)$ containing an open interval.
\end{enumerate}
In the last two assertions the graphs on $\NN$ may use parameters.
\end{theorem}
\begin{proof}
Take $a_i=1/(1+i)$ for the first implication. For the second, set $b=a$. For $0<\theta<1$ and each $i$ take the first $j$ with $a_j\le \theta a_i$. Then $j>i$ and $a_{j-1}>\theta a_i$, so $\theta a_j/a_{j-1}<a_j/a_i\le\theta$. The choice of $j$ need not be definable.

Suppose $J\subset L(a,b)$ is open and nonempty. As in Proposition~\ref{field}, $H$ is non-affine. Choose a positive rational $c$ and a bounded open interval $I$ with $\overline I$ in the domain such that $H''$ is nonzero of constant sign on a neighborhood of $\overline I$ and $cH'(\overline I)\subset J$. This is possible by first scaling the positive derivative at a point of nonzero curvature. Fix $i_0$ so that $\overline I+[0,a_i]$ stays in this neighborhood for every $i\ge i_0$. For such $i$ define a partial map from pairs of indices to $v\in I$ by
\[
 c\big(H(v+a_i)-H(v)\big)=b_j .
\]
The left side is strictly monotone in $v$ and rational scaling uses addition alone. Its image points $v$ are dense in $I$: for any $v_1<v<v_2$ there are arbitrarily late pairs with quotient approaching $cH'(v)$. The endpoint difference quotients tend to $cH'(v_1)$ and $cH'(v_2)$, which strictly bracket this value. Continuity gives a solution in $(v_1,v_2)$.
Order pairs by sum and then first coordinate. This definable order has finite initial segments. Assign each solution its first pair and use the induced order. The infinite image has order type $\omega$. Now apply Proposition~\ref{field} and its parameter-removal argument.
\end{proof}

\section{The obstruction at fixed phases}\label{fixed}
For the estimates in this section take $C^2$ coordinates with positive derivatives, retaining the same rays and $p\ne q$. Put
\[
 G(t)=H(t)-t,\qquad d(t)=|G(t+1)-G(t)|.
\]
Since $G(t+1)-G(t)=A(E_q(X(t)))-A(E_p(X(t)))$, its sign is always $\operatorname{sgn}(p-q)$.
\begin{lemma}\label{sep}
For every $\epsilon>0$ and every $M>0$, as $t\to\infty$,
\[
 \sup_{v\ge\epsilon}d(t+v)/d(t)^M\longrightarrow0.
\]
Moreover $G(n+u)$ converges locally uniformly to a continuous one-periodic function $P(u)$, $G(t)-P(t)\to0$, and
\[
 r(t):=|G(t)-P(t)|=\sum_{k\ge0} d(t+k)\sim d(t).
\]
\end{lemma}
\begin{proof}
We record the bounds underlying \cite[Proposition 3.6]{C}. From
$A'(E_p(x))=e^{-x}A'(x)$, propagation from a late compact fundamental interval gives $A'$ bounded above, then $A'(y)=O(1/y)$. Since $E_p(x)^2 e^{-x}\ge x^2$ eventually, the same propagation gives $A'(y)\ge c/y^2$ for a constant $c>0$. The mean value theorem gives
\[
 c_1e^{-2X(t)}\le d(t)=|A(E_q(X(t)))-A(E_p(X(t)))|
 \le c_2e^{-X(t)}.
\]
The same propagation for $B$ gives $c'/y^2\le B'(y)\le C'/y$ on a tail, hence $X'(t)\ge c_3X(t)$ eventually. Thus $X(t-1+\epsilon)-X(t-1)\to\infty$. Applying $X(s+1)=e^{X(s)}-q$ yields $X(t+\epsilon)/X(t)\to\infty$. The ratio is bounded by $c_2c_1^{-M}\exp(2MX(t)-X(t+\epsilon))$.
Taking $\epsilon=M=1$ gives $d(t+1)/d(t)\to0$, hence $d(t+1)\le d(t)/2$ on a tail. Thus the successive differences of $G(n+u)$ are uniformly summable on each compact $u$-interval. The continuous limit is one-periodic by reindexing. Uniform convergence on $[0,1]$ gives the full asymptotic. Telescoping at any fixed $t$ and using the common sign gives the series and $d(t)=r(t)-r(t+1)$. In particular $r(t)\sim d(t)$, since the tail after the first term is at most $2d(t+1)$ once successive ratios are below $1/2$.
\end{proof}

Let $t_k>T$ increase to infinity with gaps bounded below by a positive constant. This includes the increasing enumeration of $n+u$ for $n\ge n_0$ and $u$ in any nonempty finite subset of $[0,1)$.

\begin{theorem}[Application of Friedman--Miller]\label{sparse}
Let $S=\{r(t_k)\}$, and expand $\R_{\rm an}$ by all subsets of all finite Cartesian powers of $S$. Every countable definable subset of the line in this expansion has countable closure. If positive null sequences $a,b$ take values in countable definable sets of this expansion, then $L(a,b)$ is countable, even for arbitrary selections.
\end{theorem}
\begin{proof}
By Lemma~\ref{sep} and $r\sim d$, $\phi_k=1/r(t_k)$ satisfies $\phi_k^M/\phi_{k+1}\to0$ for every $M>0$. Polynomial boundedness of $\R_{\rm an}$ \cite[Facts 3.1(1), p.~1380, with $K=\mathbb Q$]{vdD} gives $f(\phi_k)/\phi_{k+1}\to0$ for every definable unary function in that base. Discard finitely many initial terms to ensure strict increase. Arbitrary relations involving the discarded values are recovered by finitely many slices, naming those values as parameters. By \cite{FM} the expansion by all relations on the reciprocal range is $d$-minimal. Inversion transfers all the named relations to $S$. A countable definable set $Y$ has empty interior, hence is a finite union of discrete sets $D_i$. Each $D_i$ is nowhere dense, so $\overline Y=\bigcup_i\overline{D_i}$ has empty interior. The set $\overline Y$ is definable from $Y$. Applying the same decomposition again gives countability since discrete subsets of the line are countable. Apply this to the set of positive quotients of the two containing sets.
\end{proof}

\begin{cor}\label{analytic}
For fixed finite phases as above one may use both $r$ and $d$ samples. In particular, with $K$ their union together with zero, any finite union of images
\[
 \{f(z)/g(z):z\in K^\ell,\ g(z)\ne0\}
\]
for $f,g$ real-valued and real analytic near $K^\ell$ has countable closure and cannot supply the two sequences of Theorem~\ref{criterion}(3).
\end{cor}
\begin{proof}
Fixed phases ensure that every sampled $t$ has $t+1$ among the samples, which can fail for general separated times. The successor-in-time-by-one relation on the remainder samples is named, so differences give the defect samples. Cover the compact domain by finitely many closed boxes inside the analytic domain and rescale each box to use restricted analytic functions. The images are countable and definable, even with different finite arities.
\end{proof}
This argument also permits partial globally subanalytic maps with singularities. Fast growth is relative to the chosen base. The theorem gives no tameness conclusion for $\M$, which names the entire transition. The Abel-specific step here is the separation estimate.

\section{A continuous scale and its interaction with the drift}
Following the halving idea of \cite[Section 2.5]{C}, we measure a horizontal width. All derivatives below are external to the language.
\begin{prop}\label{width}
For $C^2$ coordinates as in Lemma~\ref{sep} and all sufficiently late $t$ there is a unique $w(t)>0$ with $2d(t+w(t))=d(t)$. With $1$ given, its graph on a tail is definable, and
\[
 w(t)\sim(\log 2)B'(X(t)),\qquad
 \frac{d(t)}{w(t+1)}=\frac{|p-q|}{\log 2}\,H'(t)(1+o(1)).
\]
Moreover $H'(n+u)\to1+P'(u)$ locally uniformly in $u$ and $1+P'$ is positive.
\end{prop}
\begin{proof}
If $L_A=A''/A'$, differentiation gives
$L_A(E_p(x))=e^{-x}(L_A(x)-1)$.
On a late fundamental interval $L_A$ is bounded, and this estimate propagates a uniform bound since $|L_A(E_p(x))|\le (|L_A(x)|+1)/2$ eventually. It follows that $L_A(y)=O(1/y)$. The same holds for $L_B$.

Let $x=X(t)$ and $D(x)=|A(e^x-q)-A(e^x-p)|$. Integration over the fixed interval between $-p$ and $-q$ and the estimate on $L_A$ give
\[
 D(x)=|p-q|A'(e^x-p)(1+O(e^{-x}))
     =|p-q|e^{-x}A'(x)(1+O(e^{-x})).
\]
To prove eventual strict decrease without differentiating an error term, observe that
$yL_A(y)\to-1$ by the recurrence. Thus $D'(x)/D(x)$ is a positive-weight average of $e^xL_A(e^x+v)$ over that interval, tending to $-1$. This gives eventual strict decrease of $d$ and hence uniqueness and existence of the indicated half-value, and
$X(t+w(t))-X(t)\to\log 2$ by integration of the logarithmic derivative. On bounded translates of $x$, $B'$ has ratio tending uniformly to one by the estimate on $L_B$. Therefore $w(t)\sim(\log 2)B'(x)$ and in particular $w(t)\to0$. The recurrence $B'(E_q(x))=e^{-x}B'(x)$ and $H'(t)=A'(x)/B'(x)$ give the second formula.

Given $1$, define the partial graph wherever the displayed doubling equation has a unique positive solution. This agrees on a tail with the desired graph. Theorem~\ref{one} supplies $1$ using only the estimates here.

Finally
\[
 H'(t+1)/H'(t)=A'(e^x-q)/A'(e^x-p)=1+O(e^{-x}).
\]
On any late unit interval the logarithms of successive ratios along integer translates are uniformly summable since $X(t+1)\ge X(t)+1$ eventually. Thus the translated derivatives converge uniformly to a continuous positive function. Integrating on compact intervals and using the pointwise drift limit identifies it with $1+P'$. Shifting by integers handles all compact intervals.
\end{proof}

\begin{lemma}\label{smooth}
For $C^\infty$ coordinates the map $h(u)=u+P(u)$ is a $C^\infty$ lift of an orientation-preserving circle diffeomorphism. The translates $H(n+u)-n$ converge to $h$ in $C^\infty$ on compact intervals.
\end{lemma}
\begin{proof}
For $U=A,B$ with parameter $a=p,q$ respectively, repeated differentiation gives
\[
 U^{(k)}(E_a(x))=e^{-kx}\sum_{j=1}^k c_{kj}U^{(j)}(x),\qquad c_{kk}=1 .
\]
Indeed the next row results from differentiating the sum and subtracting $k$ times that sum. Induction in $k$ gives bounded derivatives of each positive order by propagation on fundamental intervals, since the top coefficient is eventually at most $1/2$ in absolute value and the lower terms are bounded. Thus $U^{(k)}(y)=O(y^{-k})$. Each $X^{(k)}(t)$ for $k\ge1$ is polynomially bounded in $x=X(t)$ by implicit differentiation and $B'(x)\ge c/x^2$.
Now the signed increment is the oriented integral of $A'(e^x+v)$ from $-p$ to $-q$. Its $j$th derivative in $x$ is $O(e^{-x})$ for each $j\ge0$, since each integrand term is a constant times $e^{kx}A^{(k+1)}(e^x+v)$ for $k=0$ when $j=0$ and $1\le k\le j$ otherwise. Composing with $X$ bounds each fixed derivative in $t$ by a polynomial in $x$ times $e^{-x}$. These bounds are summable uniformly along integer translates of compact intervals. Telescoping proves smooth convergence, and Proposition~\ref{width} gives $h'>0$.
\end{proof}

\begin{cor}
For analytic coordinates the collection of limits of $d(n+u)/w(n+u+1)$ as $n\to\infty$, with $0\le u\le1$ fixed in each limit, is a nondegenerate compact interval.
\end{cor}
\begin{proof}
The continuous periodic derivative $P'$ cannot be constant, since $P$ is nonconstant and periodic. Apply Proposition~\ref{width}.
\end{proof}
\section{Recovering the unit uniformly}
\begin{theorem}\label{one}
Let $A,B$ be $C^2$ Abel coordinates with positive derivatives on open invariant right rays for $E_p,E_q$, respectively, with $p\ne q$. A single parameter-free formula in $<,+,H$ defines $1$ for all such transitions, including those with constant limiting drift.
\end{theorem}
\begin{proof}
Lemma~\ref{sep} supplies $P$ without Fact~\ref{inputs}. We give the formula in stages. Subtraction, zero and absolute value abbreviate their ordered additive graphs. An occurrence of a partial function in a comparison requires the indicated graph value to exist. Set $G(t)=H(t)-t$ and define
\begin{align*}
 \Lambda(s)&\iff\forall e>0\ \exists b\ \forall t>b\quad |G(t+s)-G(t)|<e,\\
 \Pi(u,y)&\iff\forall e>0\ \exists b\ \forall s>b\quad
   (\Lambda(s)\ \Rightarrow\ |G(u+s)-y|<e).
\end{align*}
Then $\Lambda=\operatorname{Per}(P)$. Sufficiency follows from $G-P\to0$, and necessity follows by taking $t=n+u$ externally. Thus $\Lambda$ is unbounded above even when $P$ is constant. Along this set $G(u+s)\to P(u)$, so $\Pi$ is precisely the graph of $P$. Next put
\begin{align*}
 R(t,z)&\iff\exists y\ (\Pi(t,y)\land z=|G(t)-y|),\\
 \mathrm{Half}(t,v)&\iff v>0\land\exists z\ (R(t+v,z)\land R(t,z+z)),\\
 \mathcal W(t,v)&\iff \mathrm{Half}(t,v)\land\forall a\,(\mathrm{Half}(t,a)\Rightarrow a=v).
\end{align*}
Thus $R$ defines $r$ and $\mathcal W$ defines its positive halving width $W$ wherever unique.

On a tail $r$ decreases strictly to zero by the series representation and eventual strict decrease of $d$. Let $W(t)$ be the unique positive solution of
$r(t+W(t))+r(t+W(t))=r(t)$ there. Use the graph wherever the positive solution exists uniquely, so no cutoff parameter is needed. Since $r\sim d$,
\[
 \frac{D(X(t+W(t)))}{D(X(t))}\longrightarrow\frac12.
\]
Here $D$ is as in Proposition~\ref{width}. Integrating $D'/D\to-1$ as before gives $W(t)\sim w(t)$. Consequently $W(t+1)/r(t)$ is bounded above and bounded away from zero by the positive periodic limit of the translated derivatives. For any fixed $s$,
\[
 W(t+s)\asymp d(t+s-1).
\]
The symbol $\asymp$ means two-sided comparison by positive constants. By Lemma~\ref{sep}, $W(t+s)/r(t)$ tends to zero for $s>1$ and to infinity for $s<1$. Hence
\[
 \boxed{\quad 1=\inf\{s:\exists T'\ \forall t>T'\quad W(t+s)<r(t)\}.\quad}
\]
Explicitly the formula for a candidate $x$ is
\begin{align*}
 \Sigma(s)&\iff\exists b\ \forall t>b\ \exists v,z\
  (\mathcal W(t+s,v)\land R(t,z)\land v<z),\\
 \mathrm{Low}(x)&\iff\forall s\,(\Sigma(s)\Rightarrow x\le s),\\
 \mathrm{One}(x)&\iff \mathrm{Low}(x)\land\forall y\,(\mathrm{Low}(y)\Rightarrow y\le x).
\end{align*}
Only the final predicate $\mathrm{One}$ is needed after substitution. Membership of the endpoint in $\Sigma$ is immaterial. No numerical unit occurs in these predicates.
\end{proof}

\begin{cor}\label{flat}
The nonconstant drift assertion cannot in general be retained for smooth coordinates. Starting from any analytic pair as above, replace $A$ by $\widetilde A=h^{-1}\circ A$. This smooth Abel coordinate has positive derivative and the new limiting drift is zero.
\end{cor}
\begin{proof}
By Lemma~\ref{smooth}, $h^{-1}$ commutes with unit translation and has bounded derivative. Apply it to $H(t)=h(t)+o(1)$.
\end{proof}
For nonconstant $P$ write $\operatorname{Per}(P)=m^{-1}\Z$ with $m$ a positive integer, as in the proof of Proposition~\ref{field}. For the analytic family, \cite[Section 9, Question 2]{T} asks whether $m=1$ for distinct Kneser bases. Neither that work nor this one exhibits an analytic example with $m>1$. On a family with $m=1$ we would have $\Lambda=\Z$ and could use its least positive element. In Corollary~\ref{flat}, however, $\Lambda=\R$ and there is no such element.

Recovering $1$ uniformly does not supply a uniform definition of its integer multiples. If the period indices $m$ are bounded by a fixed integer $M_0$, one can recover $\Z$ uniformly on that subfamily by distinguishing the finitely many cases $m\min\Lambda_{>0}=1$ and taking $m\Lambda$ by repeated addition.

\section{What moving samples can detect}
Theorem~\ref{sparse} applies separately to $w(t_k+1)$ or $W(t_k+1)$ in place of $r(t_k)$, since both widths are comparable to $d(t_k)$. Comparability alone gives no fast-sequence estimate for the merged ranges. We now treat mixed quotients directly.

\begin{theorem}\label{mixed}
Assume $C^2$ coordinates. Let $u_n$ lie in a compact interval of length strictly less than one, let $C$ be its cluster set and put $t_n=n+u_n$. For all sufficiently large $n$ consider the four values
\[
 d(t_n),\quad r(t_n),\quad w(t_n+1),\quad W(t_n+1).
\]
Write $Q(u)=|p-q|h'(u)/\log 2$. Take the union over all ordered pairs of these four types, including equal types. For each pair let both indices tend independently to infinity. The resulting set of positive finite quotient limits is exactly
\[
 \mathcal D(C):=\{1\}\ \cup\ Q(C)\ \cup\ \{1/y:y\in Q(C)\}.
\]
For analytic coordinates, this set contains an open interval if and only if $C$ has interior. In that analytic setting, if the phase sequence is definable and this happens, its values restricted to an interval directly satisfy the dense-order condition (1) of Proposition~\ref{field}.
\end{theorem}
\begin{proof}
All four values are comparable to $d(t_n)$ with uniform constants. Distinct indices give times separated by at least one minus the window length. Lemma~\ref{sep} therefore forces eventual equality of indices for any convergent quotient with positive finite limit. On the diagonal, compactness, $r\sim d$, $W\sim w$ and Proposition~\ref{width} give exactly the displayed set, including attainment along subsequences.

Now assume analytic coordinates. By Lemma~\ref{smooth}, $Q$ is $C^1$, and it is constant on no interval by Fact~\ref{inputs}, so an interval in $C$ suffices. Conversely, if $C$ is nowhere dense, its critical part has image of measure zero by the one-dimensional Sard theorem, and that image is compact. Cover the regular part by closed intervals with rational endpoints on which $Q'\ne0$ and hence $Q$ is strictly monotone, taking intersections with $C$. Their images are compact and nowhere dense by the homeomorphism property. Baire's theorem excludes interior in $Q(C)$, hence also in the finite union above. Finally, in an interval inside $C$ the sample values are dense and ordering distinct values by first occurrence gives type $\omega$.
\end{proof}
For the diagonal test $d(t_n)/w(t_n+1)$ alone, any compact phase interval works, including $[0,1]$. Proposition~\ref{edge} treats the full set of quotients at length one. The length restriction controls off-diagonal collisions. In particular, an implicit equation selecting just one phase in a shorter window cannot evade the density requirement through these raw quotients.

\begin{prop}[Collisions at the halving scale]\label{collision}
Along any two sequences $t_i,s_i\to\infty$, for $C^2$ coordinates as above and $0<\lambda<\infty$ one has
\[
 \frac{d(s_i)}{d(t_i)}\to\lambda
 \quad\Longleftrightarrow\quad
 \frac{s_i-t_i}{w(t_i)}\to-\frac{\log\lambda}{\log 2}.
\]
\end{prop}
\begin{proof}
Write $s=s_i$ and $t=t_i$. Integration of $D'/D\to-1$ makes the left condition equivalent to $X(s)-X(t)\to-\log\lambda$. For bounded $z$,
\[
 \frac{B(x+z)-B(x)}{w(t)}=\frac{z}{\log 2}+o(1),\qquad x=X(t),
\]
uniformly by the estimate on $L_B$. Conversely a bounded normalized time difference forces bounded $X(s)-X(t)$ by bracketing with sufficiently large fixed positive and negative $z$. The same estimate finishes the proof.
\end{proof}
For example, fixing positive integers $\mu,\nu$ and solving $\mu d(s)=\nu d(t)$ on the decreasing tail gives just one limiting normalized displacement. Finitely many such rules with a common reference time give only finitely many limiting pairwise ratios of defects. A variable choice of reference scales or cancellation between comparable values requires a separate argument.

\begin{cor}[A displacement criterion]\label{disp}
For a $C^2$ transition with nonconstant limiting drift, ordinary multiplication is definable if and only if some definable sequences $t_i,s_i\to+\infty$ on $\NN$ have normalized differences $(s_i-t_i)/w(t_i)$ whose set of finite subsequential limits has nonempty interior. One may require $t_i=n_0+i$ for an integer $n_0$ and $0\le s_i-t_i\le w(t_i)$. Parameters are allowed for the sequences.
\end{cor}
\begin{proof}
Every finite limit $\delta$ gives a diagonal quotient limit $2^{-\delta}$ for $a_i=d(t_i)$ and $b_i=d(s_i)$ by Proposition~\ref{collision}. The image of an open interval under this map is open, so Theorem~\ref{criterion} applies. Conversely, given multiplication and $\NN$, take $q_i=(i-j^2)/(2j+1)$ where $j\in\NN$ is uniquely specified by $j^2\le i<(j+1)^2$. Each block gives a grid of mesh $1/(2j+1)$, hence the cluster set is $[0,1]$. Choose $n_0$ on the tail of uniqueness and set $s_i=t_i+q_iw(t_i)$ with $t_i=n_0+i$. Multiplication is used only in this converse direction.
\end{proof}

\begin{prop}[The endpoint of the phase window]\label{edge}
For $C^2$ coordinates let $u_n\in[\alpha,\alpha+1]$, $t_n=n+u_n$, $C$ the cluster set of the phases and $\rho=Q(\alpha)$. Let $\Delta$ be the set of finite subsequential limits of $(t_{n+1}-t_n)/w(t_n)$. The set of positive finite quotient limits over the ordered pairs of Theorem~\ref{mixed} is
\[
 \mathcal D(C)\ \cup\
 \{2^{\sigma\delta}\rho^j:\delta\in\Delta,\ \sigma\in\{-1,1\},\
 j\in\{-1,0,1\}\}.
\]
For analytic coordinates this set has nonempty interior exactly when $C$ or $\Delta$ has nonempty interior. In this analytic case, if the phases are definable and either interior is nonempty, $\M$ defines ordinary multiplication without parameters.
\end{prop}
\begin{proof}
Pass to a subsequence with fixed numerator and denominator types and fixed index order. Extract again so the indices coincide, differ by one, or differ by at least two. The diagonal gives the earlier set. In the last case the gap is at least one, excluding a positive finite limit. For adjacent indices such a limit forces the time gap to tend to zero by Lemma~\ref{sep} and comparability. Hence $u_n\to\alpha+1$ and $u_{n+1}\to\alpha$ along that subsequence. Relative to the defect at each time, the factors for $d,r,w(\cdot+1),W(\cdot+1)$ tend respectively to $1,1,1/\rho,1/\rho$ by periodicity. Dividing out the two factors leaves a defect quotient with positive finite limit. Proposition~\ref{collision} gives a finite limiting normalized gap $\delta$. The defect quotient tends to $2^{-\delta}$ for the later index in the numerator and to $2^\delta$ for the reverse orientation. Conversely every finite normalized limit forces the gap to vanish since $w(t_n)\to0$. Either orientation and all three factor ratios can then be realized.

The set $\Delta$ is closed in $\R$, being the intersection of the closures of all tails. For each fixed $\sigma,j$, the map $\delta\mapsto 2^{\sigma\delta}\rho^j$ is a homeomorphism from $\R$ onto $(0,\infty)$. Its image of $\Delta$ is relatively closed there. Since $\mathcal D(C)$ is compact, this finite union has interior exactly when $\mathcal D(C)$ or $\Delta$ does. For analytic coordinates the diagonal argument of Theorem~\ref{mixed} replaces $\mathcal D(C)$ by $C$ in this test. For definable phases, interior of $C$ gives the dense order directly. For interior of $\Delta$ apply Corollary~\ref{disp} with $s_n=t_{n+1}$. In either case Proposition~\ref{field} and its proof remove parameters.
\end{proof}

\paragraph{Sharpness.}
Choose an external sequence $\delta_k$ with cluster set $[1,2]$ and values in that interval. For large $k$ put
\[
 t_{2k}=2k+1,\qquad t_{2k+1}=2k+1+\delta_k w(2k+1).
\]
Then $u_n\in[0,1]$ and $C=\{0,1\}$, yet the adjacent defect ratios with even denominator index have cluster set $[1/4,1/2]$. This is a sharpness example for arbitrary samples. No definability of the chosen sequence is asserted.

\section{A topological criterion for multiplication}\label{noise}
A structure is \emph{noiseless} if every definable subset of the line has nonempty interior or is nowhere dense. Equivalently, no definable set is dense and codense (dense with dense complement) in a nonempty open interval. We allow parameters.

Hieronymi and Walsberg \cite[p.~7, \emph{Extensions and Lean}]{Miller} announce that their argument extends to type~A expansions of the ordered additive group. That extension is not proved in the cited version. We use only their theorem for expansions of the real field \cite[Theorem A, p.~2]{Miller}. For Abel transitions the interval field and the defect $d$ give a direct reduction to that case.

\begin{theorem}\label{top}
For every $C^2$ transition of Proposition~\ref{field}, $\M$ is of type~A if and only if it is noiseless. Regardless of the limiting drift, the following are equivalent:
\begin{enumerate}
\item $\M$ defines both $\Z$ and ordinary real multiplication.
\item Some definable set and its complement are both dense in a nonempty open interval.
\end{enumerate}
If $P$ is nonconstant, condition~(1) can be replaced by definability of ordinary real multiplication alone.
\end{theorem}
\begin{proof}
A definable dense order of type $\omega$ has countable underlying set, hence dense complement. This proves one implication. For the other, suppose $\M$ is of type~A. We reduce to the real-field case of \cite[Theorem A]{Miller}. Two features of this reduction matter: we must cover the entire line, and we must account for the open core.

\paragraph{Moving the field to the line.}
Let $I$ carry the ordered field of Proposition~\ref{field}. Choose $c\in I$ and $b$ sufficiently large that $[c-d(b),c+d(b)]\subset I$ and $d$ decreases strictly on $[b,\infty)$. By Lemma~\ref{sep} and Proposition~\ref{width},
\[
 g(x)=
 \begin{cases}
 c+d(b)-d(b+x),&x\ge0,\\
 c-d(b)+d(b-x),&x<0
 \end{cases}
\]
is a definable increasing homeomorphism of $\R$ onto $J=(c-d(b),c+d(b))$. In the field on $I$ there is a definable increasing bijection from $J$ onto $I$. Indeed, writing $J=(\ell_-,\ell_+)$, the formula
\[
 y\longmapsto (\ell_+-y)^{-1}-(y-\ell_-)^{-1}
\]
uses only the \emph{interval field} operations. In real-field coordinates this function is continuous and strictly increasing with limits $-\infty$ and $+\infty$ at the endpoints. Composing with $g$ and pulling the field back gives definable operations $\oplus,\otimes$ on the line with its original order.

\paragraph{Applying the open-core theorem.}
Let $\eta$ be an ordered-field isomorphism from \mbox{$(\R,{<},\oplus,\otimes)$} to the usual real field. It is a homeomorphism. We do not require it to be definable. Expand the usual real field by the coordinatewise $\eta$-images of the graphs of the original addition and $H$, obtaining $\mathcal N$. Pullback of every $\mathcal N$-definable relation is $\M$-definable, since the field operations pull back to $\oplus,\otimes$. Conversely the transported graphs and the order recover all images of $\M$-definable relations.

If $\mathcal N$ defined the usual $\Z$, it would define a dense $\omega$-order on the positive rationals. Its pullback is dense in the open ray $\eta^{-1}((0,\infty))$, contradicting type~A. This excludes $\Z$ in the transported field even when $\M$ defines the ambient integers.

The open core is the reduct generated by all definable open sets in all arities. The transported addition graph is closed. The transported graph of $H$ is relatively closed over an open ray, hence is the intersection of its closure with an open strip. The closure and strip are definable in $\mathcal N$. The usual field operations have closed graphs, and the strict order is open. Thus all basic relations are definable in the open core. By \cite[Theorem A]{Miller}, the open core of $\mathcal N$ is noiseless, hence so is $\mathcal N$. The homeomorphism $\eta$ transfers noiselessness back to $\M$. Proposition~\ref{field} identifies failure of type~A with (1), while failure of noiselessness is (2). For nonconstant $P$, the same proposition supplies $\Z$ independently.
\end{proof}

\paragraph{Remaining questions.}
Can an unequal analytic transition be of type~A? By Proposition~\ref{field}, excluding this case would establish ordinary multiplication for all such transitions. Equivalently, one could construct the sequences of Corollary~\ref{disp} in each case. By Theorem~\ref{top} it also suffices, for each transition, to define a single set that is dense and codense in some open interval, with no countability or enumeration requirement. Are there uniform definitions of $\Z$ or of multiplication on the analytic family?

Can multiplication on $\NN$ be obtained separately? Adding all subsets of all finite powers of $\NN$ to the ordered additive group defines arithmetic on $\NN$, yet every definable subset of the line is a union of an open set and a discrete set \cite[Introduction]{HT}. This excludes real multiplication, which would define the rationals. For the smooth transition in Corollary~\ref{flat}, is $\Z$ definable? Could that structure be o-minimal? Failure to define $\Z$ forces type~A by Proposition~\ref{field}. An o-minimal example would be both type~A and field-type. Defining $\Z$ and being o-minimal are mutually exclusive, but we have not shown that they exhaust the possibilities here.

\appendix
\section{An elementary proof for analytic quotients}
The following special case of Corollary~\ref{analytic} uses only scale separation and analytic germs.
\begin{prop}
Let $\varnothing\ne F\subset[0,1)$ be finite and put $K=\{0\}\cup\{d(n+u):n\in\NN,\ n\ge n_0,\ u\in F\}$ for sufficiently large $n_0$. If $f,g$ are real-valued and real analytic near $K^\ell$, the set
\[
 \{f(z)/g(z): z\in K^\ell,\ g(z)\ne0\}
\]
has countable closure in $\R$. The conclusion extends to finite unions of such sets and to quotients of their nonzero values.
\end{prop}
\begin{proof}
Consider any convergent sequence of quotients. Choose one representative sampling time per nonzero value. If a coordinate takes zero infinitely often, pass to those terms and freeze it. By further extraction each coordinate is constant or its sampling times tend to infinity. The constants have only countably many possibilities. Among the moving coordinates, fix the weak ordering of the sampling times along a further subsequence and merge equal times. Distinct times differ by at least a fixed positive amount because there are only finitely many phases. If there are $k$ moving variables in order of increasing time, their values $z_1,\ldots,z_k$ tend to zero and
\[
 z_{j+1}=o(z_j^M)\quad\text{for every }M>0
\]
by Lemma~\ref{sep}. The substitutions yield two analytic germs at zero. If no variables move the limit is already a value in the given countable set.

Every nonzero such germ $\Phi$ has along these tuples a leading form
\[
 \Phi(z)=c\,z_1^{a_1}\cdots z_k^{a_k}(1+o(1)),\qquad c\ne0,
\]
with exponents and coefficient depending only on the germ and ordering. To see this, factor the least power $z_k^{a_k}$ whose coefficient $\Psi(z_1,\ldots,z_{k-1})$ is a nonzero germ. The remaining factor is $\Psi+O(z_k)$ on a smaller box. Eventually $0<z_k<\cdots<z_1<1$. Inductively $\Psi$ is asymptotic to a nonzero monomial, whose absolute value is bounded below by a constant times $z_{k-1}^{a_1+\cdots+a_{k-1}}$. Taking $M=\max(1,a_1+\cdots+a_{k-1})$ makes the remainder negligible even when all these exponents vanish. The one-variable step is Taylor's theorem.

The denominator germ cannot vanish identically. A zero numerator germ gives limit zero. Otherwise the last differing exponent determines whether the ratio tends to zero or diverges in absolute value, since any power of the later variable dominates all fixed inverse powers of the earlier variables in the product. For equal exponent vectors the limit is the ratio of the leading coefficients. Each fixed choice of constants, identifications and ordering thus yields at most one finite limit. There are countably many choices.
For a finite collection of images, take the union of their closures. A quotient of two nonzero image values is another analytic quotient on the product of the two input spaces, so the conclusion also applies to their ratios.
\end{proof}

\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) developed the arguments and drafted and revised the manuscript. In particular, it derived the mixed endpoint formula, the compact-set decoding argument and the transfer to the entire line in Theorem~\ref{top}. Anthropic Claude Opus 5.6, Google Gemini 3.1 Pro and Google Gemini 3 Flash reviewed the manuscript at various stages. Claude suggested the fast-sequence application, the remainder, the critical-value argument, the displacement equivalence, the endpoint example, the field-type discussion, the endpoint interior criterion and the use of Miller's conjecture on the interval field.


\begin{thebibliography}{99}
\bibitem{FM} H. Friedman and C. Miller, Expansions of o-minimal structures by fast sequences, J. Symbolic Logic 70 (2005), 410--418. \href{https://doi.org/10.2178/jsl/1120224720}{doi:10.2178/jsl/1120224720}.
\bibitem{Hi} P. Hieronymi, Defining the set of integers in expansions of the real field by a closed discrete set, \href{https://doi.org/10.1090/S0002-9939-10-10268-8}{Proc. Amer. Math. Soc. 138 (2010), 2163--2168}. Numbering follows \href{https://arxiv.org/abs/0906.4972v2}{arXiv:0906.4972v2}.
\bibitem{HT} P. Hieronymi and M. Tychonievich, Interpreting the projective hierarchy in expansions of the real line, \href{https://doi.org/10.1090/S0002-9939-2014-12023-5}{Proc. Amer. Math. Soc. 142 (2014), 3259--3267}.
\bibitem{CKP} A. Chernikov, E. Kaplan and A. Padgett, A transexponential o-minimal structure, \href{https://arxiv.org/abs/2612.33644}{arXiv:2612.33644} (2026).
\bibitem{J1} J. Justus, A phase law for mixed-base tetration: logarithmic tails, cocycle structure, and singular asymptotics, \href{https://doi.org/10.5281/zenodo.21346803}{Zenodo, doi:10.5281/zenodo.21346803} (2026).
\bibitem{J2} J. Justus, The mixed-base tetration phase map is a circle diffeomorphism, \href{https://doi.org/10.5281/zenodo.21361967}{Zenodo, doi:10.5281/zenodo.21361967} (2026).
\bibitem{vdD} L. van den Dries and C. Miller, Extending Tamm's theorem, \href{https://www.numdam.org/item/AIF_1994__44_5_1367_0/}{Ann. Inst. Fourier 44 (1994), 1367--1395}.
\bibitem{C} E. Kato, Defining the integers from pairs of individually o-minimal iteration structures, \href{https://hexagonmath.org/2612.10176v2}{Hexagon 2612.10176v2} (2026).
\bibitem{T} E. Kato, Change of base in tetration defines the integers, \href{https://hexagonmath.org/2612.08229v2}{Hexagon 2612.08229v2} (2026).
\bibitem{FHW} A. Fornasiero, P. Hieronymi and E. Walsberg, How to avoid a compact set, \href{https://doi.org/10.1016/j.aim.2017.07.011}{Adv. Math. 317 (2017), 758--785}.
\bibitem{HW} P. Hieronymi and E. Walsberg, A tetrachotomy for expansions of the real ordered additive group, \href{https://doi.org/10.1007/s00029-021-00668-9}{Selecta Math. (N.S.) 27 (2021), Art. 54}. See also \href{https://arxiv.org/abs/1709.03150v3}{arXiv:1709.03150v3}.
\bibitem{Miller} P. Hieronymi and E. Walsberg, A proof of Miller's conjecture, \href{https://arxiv.org/abs/2612.28259v1}{arXiv:2612.28259v1} (2026).
\end{thebibliography}
\end{document}